\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=3cm]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Metric approximation and Schauder bases in Lipschitz-free spaces over subsets of finite-dimensional spaces},
  pdfauthor={Samir Hamad},pdflang={en},bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\ran}{ran}

\begin{document}
\title[Metric approximation and Schauder bases]
{Metric approximation and Schauder bases in Lipschitz-free spaces
over subsets of finite-dimensional spaces}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{21 December 2026}

\begin{abstract}
We prove that the Lipschitz-free space over every subset of a
finite-dimensional Euclidean space has the metric approximation
property. This conclusion fails for arbitrary norms. We construct
a compact Lipschitz graph over the four-dimensional cube in some
$\ell_\infty^N$ whose free space fails the metric approximation
property. We also obtain a fixed graph for which failure occurs
along a sequence of smooth uniformly convex norms converging to
the Euclidean norm. The main ingredient in the construction is that
$\Lip_0([0,1]^2)$ fails the approximation property. In particular,
$\Lip_0(X)$ has the approximation property for a real normed space
$X$ if and only if $\dim X\le1$. For every subset of a
finite-dimensional normed space the free space admits a Schauder
basis. On a countably infinite compact subset of the Euclidean plane
the infimum of the basis constants is strictly greater than one,
although one basis has contractive partial sums from index $255$ on.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

All spaces and linear operators are real. For a metric space $(M,d)$
with distinguished point $o$, let $\Lip_0(M)$ be the Banach space of
Lipschitz functions $f:M\to\R$ vanishing at $o$, with norm
\[
 \|f\|_{\Lip}=\sup_{x\ne y}\frac{|f(x)-f(y)|}{d(x,y)} .
\]
The Lipschitz-free space $\F(M)$ is the closed linear span in
$\Lip_0(M)^*$ of the evaluations $\delta_x$, $x\in M$. We write
$\F(M,d)$ when several distances on $M$ are under consideration.

Recall that a Banach space has the approximation property (AP) if
its identity is a limit of finite-rank operators for the topology of
uniform convergence on compact sets. For the $\lambda$-bounded
approximation property ($\lambda$-BAP) we require the approximating
operators to have norm at most $\lambda$. The metric approximation
property (MAP) is the $1$-BAP. We write BAP if some finite bound
suffices.

\subsection{The choice of norm}
Lancien and Perneck\'a \cite{LP} proved that $\F(M)$ has the BAP
whenever $M$ is doubling. This applies to every subset of every
finite-dimensional normed space. Godefroy \cite[Problem~6.4]{GodefroySurvey}
asked about the MAP for subsets of $\R^n$. We first give the answer
for the Euclidean distance.

\begin{theorem}\label{thm:map}
Let $M$ be any nonempty subset of $(\R^n,|\cdot|_2)$. There are
finite-rank contractions $T_j$ on $\F(M)$ such that $T_j\mu\to\mu$
in norm for every $\mu\in\F(M)$.
\end{theorem}

On a separable space this sequential formulation is equivalent to
the MAP. More generally, Theorem~\ref{thm:hilbert} below applies to
every doubling subset of a Hilbert space. For other ambient norms,
Perneck\'a and Smith \cite{PerneckaSmith} obtained the MAP for
compact convex sets and Smith and Talimdjioski \cite{ST} for closed
$C^1$ submanifolds. The question for arbitrary closed subsets of
finite-dimensional Banach spaces, as formulated in the introduction
of \cite{ST}, has a negative answer.

\begin{theorem}\label{main}
There are a finite $N$, a compact Lipschitz graph $M\subset\R^N$
over $[0,1]^4$ and a number $\eta>0$ such that $\F(M,d_\infty)$
fails the $(1+\eta)$-BAP. Here $d_\infty$ is the distance induced by
the maximum norm. On the same set $\F(M,d_2)$ has the MAP.
\end{theorem}

In fact, the change in the ambient norm can be arbitrarily small.

\begin{theorem}\label{thm:close}
For some finite $N$ there are a compact Lipschitz graph
$K\subset\R^N$ over $[0,1]^4$ and uniformly convex norms $p_j$,
smooth away from the origin, such that
\[
    \sup_{|z|_2=1}|p_j(z)-1|\longrightarrow0
    \quad\text{and}\quad
    \F(K,p_j)\text{ fails the MAP for every }j .
\]
The Lipschitz constant of the defining function in Euclidean norms
can be made arbitrarily small.
\end{theorem}

Here and below a norm used as a metric denotes its induced distance.
The graph in Theorem~\ref{thm:close} is fixed throughout the
sequence. By Theorem~\ref{thm:map}, its free space for the limiting
norm has the MAP. For the graph in Theorem~\ref{main}
failure persists for all sufficiently large finite $\ell_p$ exponents.

\subsection{Approximation on the dual}
A separate question asks whether $\Lip_0(\R^n)$ has the AP for
$n\ge2$ (see \cite[slide~4]{Russo}). The AP here refers to the
Lipschitz norm. Approximating the identity strongly by contractions
on a free space gives pointwise weak-star convergence of the adjoints.
The next theorem shows how far this can be from norm approximation.

\begin{theorem}\label{square}
For $Q=[0,1]^2$ with base point $0$, the space $\Lip_0(Q)$ fails
the AP for every norm on the plane.
\end{theorem}

It follows that $\Lip_0(X)$ has the AP for a normed space $X$ exactly
when $\dim X\le1$ (Corollary~\ref{cor:dim}). For infinite-dimensional
Banach spaces see also \cite[Corollary~6.6]{HamadLip}. Our proof
uses only a complemented copy of $\Lip_0(Q)$ in this case.

\subsection{Bases}
H\'ajek and Perneck\'a constructed bases for $\F(\R^n)$ and asked
about all subsets \cite[Problem~4.1]{HP}. If $(P_j)$ are the partial
sum projections of a Schauder basis, its basis constant is
$\sup_j\|P_j\|$. We allow finite bases, including the empty basis of
the zero space.

\begin{theorem}\label{thm:bases}
For every nonempty subset $M$ of an $n$-dimensional normed space,
$\F(M)$ has a Schauder basis. If $M$ is infinite, one can take the
basis constant at most $Cn^{3/2}$, and at most $Cn$ in the Euclidean
case, with an absolute constant $C$.
\end{theorem}

In particular the spaces in Theorems~\ref{main} and \ref{thm:close}
have bases for all the indicated metrics. A monotone basis, that is,
one with contractive partial sums, implies the MAP. Even for a
countable Euclidean compactum the converse can fail quantitatively.

\begin{theorem}\label{thm:mono}
There is a countably infinite compact set $M$ in the Euclidean plane
with a single accumulation point such that the infimum of the basis
constants of $\F(M)$ is greater than one. There is a basis of $\F(M)$
whose partial sum projections satisfy $\|P_j\|=1$ for every $j\ge255$.
\end{theorem}

Dalet \cite{Dalet} proved the MAP for all countable compact metric
spaces. For this particular set the tail of the basis gives the
approximating contractions explicitly.

\subsection{Outline}
In Section~\ref{sec:map} a separating functional is represented by
a measure on secants. Only the diagonal part of the measure requires
control of derivatives. A test with translates of the distance
function gives the directions along which to smooth. We use
orthogonal projections to keep the constant one.
Section~\ref{sec:other} gives a finite-dimensional argument using
the decomposability bundle. It applies, in particular, to every
normed plane.

In Sections~\ref{sec:tree} and \ref{sec:square} we adapt the tree
average of Liu and Shen \cite[Lemma~2]{LS}. Two independent
coordinates at each vertex permit a correction which has mean zero
in different variables in the two copies of the tree. On the square
we read these variables at different frequencies along the two axes.
Section~\ref{sec:graph} uses translations in two more variables to
turn uniform approximation of evaluations on a graph into norm
approximation of finitely many functions on the square.

The basis proof in Section~\ref{sec:bases} uses rectangular grids
refined one coordinate at a time. It develops the construction of
the preliminary manuscript \emph{Schauder bases in Lipschitz-free
spaces over subsets of Euclidean space} of 28 November 2026.
In Section~\ref{sec:monotone} we first rule out contractive hyperplane
projections for a finite planar set. We then prove a uniform gap
for bases after adjoining an $\ell_1$-summand.

\subsection{Preliminaries}
We use $\delta_o=0$, $\|\delta_x-\delta_y\|=d(x,y)$ and
$\F(M)^*=\Lip_0(M)$ isometrically. Every Lipschitz map $f:M\to Y$
to a Banach space with $f(o)=0$ has a unique linearization
$\widehat f:\F(M)\to Y$ given by $\widehat f\delta_x=f(x)$, with
$\|\widehat f\|=\Lip(f)$. This follows by testing finite sums
against the dual unit ball of $Y$. Scalar Lipschitz extension identifies
$\F(A)$ with its canonical isometric image in $\F(M)$ for
$o\in A\subset M$. Changing base point or passing to the completion
preserves the free space isometrically. A bi-Lipschitz bijection
induces an isomorphism of free spaces of distortion at most the
product of the two Lipschitz constants. We write $|\cdot|$ for the
Euclidean norm unless specified otherwise.

\section{Metric approximation for subsets of Hilbert spaces}\label{sec:map}

We prove Theorem~\ref{thm:map} in a more general setting. Recall that
a metric space is doubling if every ball of radius $r>0$ is covered
by at most $D$ balls of radius $r/2$ for a fixed finite $D$.

\begin{theorem}\label{thm:hilbert}
Let $M$ be a nonempty subset of a Hilbert space. If each closed ball
in the completion of $M$ is compact and has finite Nagata dimension,
then $\F(M)$ has the MAP. In particular this holds if $M$ is doubling.
\end{theorem}

Here finite Nagata dimension means that there are $d\in\mathbb N_0$ and $c>0$
so that, for every $s>0$, a cover by sets of diameter at most $cs$ exists in
which any set of diameter less than $s$ meets at most $d+1$ members. These
parameters may depend on the closed ball.

The only extension hypothesis we need in the compact case is the
one in the following proposition. It concerns maps defined on the
whole ambient space.

\begin{proposition}\label{thm:mainh}
Let $K$ be a nonempty compact subset of a real Hilbert space $H$, with base
point $o$, and $E=\F(K)$. Suppose that for some $C\ge1$ and every $\eta>0$
there is a map $U:H\to E$ with finite-dimensional image span such that
\[
 \Lip(U)\le C,\qquad \sup_{x\in K}\|U(x)-\delta_x\|\le\eta. \tag{A}\label{eq:approxU}
\]
Then $E$ has the metric approximation property.
\end{proposition}

We prove the proposition in three steps. We first identify, for
each finite test, a measurable family of subspaces that controls the
diagonal of a measure on secants. We then show that, at suitable
scales, $K$ fills these directions up to a small error. Finally we
smooth the maps in \eqref{eq:approxU} along finitely many of the
directions at a time.

\subsection{The separation measure}
We may take $H$ separable by passing to the closed span of $K$ and restricting
$U$. Discard the trivial singleton case. For finitely many $s_i\in K$ and
$f_i\in E^*$ let
\[
 L(G)=\sum_i f_i(G(s_i)-G(o)),\qquad
 A=\sup_T\left|\sum_i f_i(T\delta_{s_i})\right|
\]
where $T$ ranges over finite-rank contractions on $E$. It suffices to show
$|L(\delta)|\le A$. Indeed, separating the tuple $(\delta_{s_i})_i$ from the
norm closure of the convex symmetric set of tuples $(T\delta_{s_i})_i$ would
violate this inequality. Approximating increasingly long initial segments of a
dense sequence in $K$ and using contractivity gives strong convergence on $E$.

Let $D$ be the closure of $(a,b,(b-a)/\|b-a\|)$, $a\ne b$ in $K$, in
$K^2\times(B_H,\mathrm{weak})$. Set $\Omega=D\times(B_{E^*},w^*)$. This is
compact metrizable. Write $\Delta=\{a=b\}$ in $\Omega$. For smooth cylindrical
$G:H\to E$ with finite-dimensional image span put
\[
 \Gamma G(a,b,v,h)=\int_0^1 h\big(DG((1-t)a+tb)v\big)\,dt .
\]
Cylindrical means that $G$ factors smoothly through a finite-dimensional
orthogonal projection. In particular the derivative sees only finitely many
coordinates of $v$. Thus $\Gamma G$ is continuous, with norm $\Lip(G|_K)$ by
density of the actual secants. Indeed, when $a\ne b$, the integral equals
$h(G(b)-G(a))/\|b-a\|$. The linearization of $G|_K-G(o)$ has finite
rank and norm $\|\Gamma G\|_{C(\Omega)}$. Consequently
$|L(G)|\le A\|\Gamma G\|_{C(\Omega)}$, so $\Gamma G\mapsto L(G)$
defines a bounded linear functional on a subspace of $C(\Omega)$.
Hahn--Banach and the Riesz representation theorem yield a signed measure $\pi$ on $\Omega$ such that
\[
 |\pi|(\Omega)\le A,\qquad L(G)=\int_\Omega\Gamma G\,d\pi.
 \tag{B}\label{eq:sec}
\]
Let $\sigma$ be the image of $|\pi|\!\restriction_\Delta$ under $a$. Define
$Z_u\in L^\infty(\sigma;H)$ for $u\in E$ by
\[
 \int_B Z_u\,d\sigma=\int_{\Delta\cap\{a\in B\}}h(u)v\,d\pi, \qquad
 \|Z_u\|_\infty\le\|u\|.
 \tag{C}\label{eq:density}
\]
The vector on the right is Bochner integrable by separability. The density
exists by the Hilbert space Radon--Nikod\'ym property. The map $u\mapsto Z_u$
is linear. Choose a countable dense rational vector subspace
$U_0=\{u_1,u_2,\ldots\}$ of $E$ and simultaneous Borel representatives on it,
rationally linear outside one null set. Set
\[
 V_m(x)=\operatorname{span}\{Z_{u_i}(x):i\le m\},\qquad
 V(x)=\overline{\bigcup_m V_m(x)}.
\]
Denote the orthogonal projections onto $V_m(x)$ and $V(x)$ by $P_m(x)$ and
$P(x)$, respectively. Gram--Schmidt, skipping zeros, gives measurable fields,
with $P_m(x)\to P(x)$ strongly. Each $Z_u$ for $u\in E$ takes values in $V(x)$
almost everywhere by approximation in \eqref{eq:density}.

For $G=\sum_l\psi_l y_l$ of the preceding class, pair
\eqref{eq:density} with $\nabla\psi_l$. Since the sum is finite,
we may discard a common null set for the fields $Z_{y_l}$. Thus
\[
 \int_\Delta\Gamma G\,d\pi
 =\sum_l\int_K\langle\nabla\psi_l(x),Z_{y_l}(x)\rangle\,d\sigma(x)
 =\sum_l\int_K\langle P(x)\nabla\psi_l(x),Z_{y_l}(x)\rangle\,d\sigma(x).
\]
Using \eqref{eq:density} again and self-adjointness gives
\[
 \int_\Delta\Gamma G\,d\pi=\int_\Delta h(DG(a)P(a)v)\,d\pi .
\]
The projection is inserted after integration. We need no assertion
that $v$ belongs to $V(a)$ on individual diagonal secants.
The pairings in this calculation extend from simple fields to bounded Borel
fields on $K$. In particular, when such a $G$ is globally Lipschitz,
\begin{equation}\label{eq:tailh}
 \left|\int_\Delta\Gamma G\,d\pi\right|
 \le \int_K\|DG(x)|_{V_m(x)}\|\,d\sigma(x)+\Lip(G)\,b_m ,
\end{equation}
where
\[
 b_m=\int_\Delta\|(P(a)-P_m(a))v\|\,d|\pi|\longrightarrow0 .
\]
The convergence follows from dominated convergence and $\|v\|\le1$, including on the diagonal.

\subsection{Tangential approximation from scalar tests}
Suppose $\phi_j$ are smooth cylindrical scalar functions converging uniformly
to zero on $K$, with globally bounded Lipschitz constants independent of $j$.
Apply \eqref{eq:sec} to $\phi_j u$. The finite evaluation sum and the
off-diagonal integral tend to zero, the latter by dominated convergence. Hence
$\int D\phi_j(x)Z_u(x)\,d\sigma(x)\to0$. In fact for each Borel set $B\subset
K$,
\begin{equation}\label{eq:localh}
 \int_B D\phi_j(x)Z_u(x)\,d\sigma(x)\to0 .
\end{equation}
To see this, apply the same argument to $\chi\phi_j$ for a bounded smooth
cylindrical $\chi$ with bounded derivative. Only the uniform Lipschitz bound
on the restrictions to $K$ is needed for the off-diagonal integral. The term
$\phi_jD\chi$ tends uniformly to zero on $K$. Such $\chi$ form a unital
algebra separating points on $K$, hence are dense in $C(K)$ by
Stone--Weierstrass. Approximate $\mathbf1_B$ in $L^1(\sigma)$ and use
\eqref{eq:density}.

Fix $w\in H$ and $t\downarrow0$. Choose a finite-rank orthogonal projection
$Q_t$ fixing $w$ and approximating the identity within $t^2$ uniformly on $K$,
by taking a sufficiently fine finite net. In $Q_tH$ convolve the restriction
of $d_K=\dist(\cdot,K)$ with a smooth nonnegative probability kernel supported
in the ball of radius $t^2$, obtaining $f_t$. Then $\Lip(f_t)\le1$ and
$|f_t-d_K|\le t^2$ there. Put
\[
 \phi_t(z)=\int_0^1 f_t(Q_t z+st w)\,ds.
\]
These smooth cylindrical functions have Lipschitz constant at most one and
tend uniformly to zero on $K$. On $K$ the fundamental theorem of calculus
gives
\[
 D\phi_t(x)w=\frac{f_t(Q_t x+t w)-f_t(Q_t x)}{t}
            =\frac{d_K(x+t w)}t+O(t).
\]
The absolute error is at most $4t$. By \eqref{eq:localh}, applied along any sequence $t\downarrow0$,
\[
 \limsup_{t\downarrow0}\int_B \frac{d_K(x+t w)}t\,d\sigma(x)
 \le \int_B\|w-Z_u(x)\|\,d\sigma(x).
\]
Sum over the cells of a finite simple approximation $W$ to $Z_u$ with $w$ the
corresponding value on each cell. Replacing $W(x)$ by $Z_u(x)$ inside $d_K$
costs at most another $\|W-Z_u\|_{L^1}$. Thus
\[
 \int_K d_K(x+tZ_u(x))/t\,d\sigma(x)\to0 .
\]
A common subsequence $r_j\downarrow0$ gives pointwise convergence to zero
almost everywhere simultaneously for $u\in U_0$ (choose summably small errors
for the first $j$ tests). At every such $x$, the functions $w\mapsto d_K(x+r_j
w)/r_j$ are equi-$1$-Lipschitz and converge to zero on a dense subset of
$V(x)$ by rational linearity. Convergence is uniform on the compact unit ball
of each $V_m(x)$. Consequently, for every fixed $m$,
\begin{equation}\label{eq:tubeh}
 \sup_{w\in V_m(x),\ \|w\|\le1} d_K(x+r_j w)/r_j\longrightarrow0
 \quad\text{for }\sigma\text{-almost every }x .
\end{equation}
The supremum is measurable by projecting a fixed countable dense subset of the unit ball of $H$.

\subsection{Smoothing along finite-dimensional subspaces}
Fix $m$ and $0<\varepsilon<1$. By Egoroff's theorem and inner regularity
choose disjoint compact sets $K_i\subset K$, finitely many, missing
$\sigma$-mass less than $\varepsilon$, and fixed subspaces $W_i$ of dimension
at most $m$, such that
\[
 \|P_m(x)-P_{W_i}\|\le\varepsilon\quad(x\in K_i),
 \qquad d_K(x+w)\le2\varepsilon r\quad
 (x\in K_i,\ w\in W_i,\ \|w\|\le r)
\]
for all sufficiently late $r=r_j$. Indeed the rank-at-most-$m$ orthogonal
projections are separable in operator norm by approximating finite orthonormal
frames. Use a countable $\varepsilon$-net, partition by first suitable
projection and discard all but finitely many pieces up to small measure. For
the distance bound compare $w$ to $P_m(x)w$ in \eqref{eq:tubeh}.

Choose smooth cylindrical cutoffs $0\le\chi_i\le1$ with disjoint supports,
bounded derivatives, and value one near $K_i$. A finite-dimensional projection
sufficiently close to the identity on the union keeps the projected compact
sets disjoint, so ordinary smooth cutoffs on its range suffice. Choose
$r=r_j\le\varepsilon$ as above so small that $Cr\sum_i\|D\chi_i\|_\infty\le1$.
Put $\eta=\varepsilon r$ and choose $U$ as in \eqref{eq:approxU}. Choose a
finite-rank orthogonal projection $Q$ containing all $W_i$ and cutoff
coordinates in its range $F$, with $\sup_K\|Qx-x\|\le\eta$.

Write $b(z)=\delta_z\in\F(H,o)$ and use the canonical isometric inclusion of $E$. For any $z\in H$,
\[
                 \|U(z)-b(z)\|\le\eta+(C+1)d_K(z).
\]
On $F$ use a smooth nonnegative probability kernel $\phi$ supported in the
$\eta$-ball. On $W_i$ take a smooth probability kernel $\rho_i$ supported in
the $r$-ball, with $\|\partial_e\rho_i\|_1\le c_m/r$ for every unit $e\in
W_i$, by scaling fixed kernels in the finitely many dimensions up to $m$. Use
the unit point mass for dimension zero. Define on $F$
\[
 U_*=(U|_F)*\phi,\qquad U_i=U_* *_{W_i}\rho_i,\qquad
 b_i=((b|_F)*\phi)*_{W_i}\rho_i .
\]
These smooth maps have Lipschitz constants at most $C,C,1$, respectively. For
$x\in K_i$, points $Qx-w-y$ in the integration region satisfy
$d_K(Qx-w-y)\le4\varepsilon r$. Differentiating the $W_i$ kernel gives
\[
 \|DU_i(Qx)e-Db_i(Qx)e\|\le (4C+5)c_m\varepsilon
 \quad(e\in W_i,\ \|e\|=1).
\]
There is no derivative cost depending on $\dim F$. For unit $u\in V_m(x)$
compare $Qu$ with $P_{W_i}u=QP_{W_i}u$, within $\varepsilon$. We obtain
\[
 \|D(U_i\circ Q)(x)|_{V_m(x)}\|\le 1+((4C+5)c_m+C)\varepsilon.
\]
Set $G=U_*\circ Q+\sum_i\chi_i((U_i-U_*)\circ Q)$. It is smooth cylindrical
with finite-dimensional image span. Since $\|U_i-U_*\|_\infty\le Cr$, the
product rule and disjoint supports give $\Lip(G)\le C+1$. Moreover
$\sup_K\|G-\delta\|\le\eta+C(2\eta+r)$, and $DG=D(U_i\circ Q)$ on $K_i$. Thus
for fixed $m$ and $\varepsilon\downarrow0$,
\[
 \limsup\int_K\|DG(x)|_{V_m(x)}\|\,d\sigma(x)\le\sigma(K).
\]
For $a\ne b$ the integrands in \eqref{eq:sec} are bounded by
$C+1$ and tend pointwise to $h(\delta_b-\delta_a)/\|b-a\|$, of
modulus at most one. Apply dominated convergence off the diagonal
and \eqref{eq:tailh} on it. First letting $\varepsilon\downarrow0$ and then $m\to\infty$ gives
\[
 |L(\delta)|\le |\pi|(\Omega\setminus\Delta)+\sigma(K)+(C+1)b_m
 \ \longrightarrow\ |\pi|(\Omega)\le A .
\]
This proves Proposition~\ref{thm:mainh}. The order of limits is essential here.

\subsection{Passage to unbounded sets}

\begin{lemma}\label{lem:radial}
Let $M$ be a pointed metric space. Suppose that the free space of
each closed ball centred at the base point has the MAP. Then
$\F(M)$ has the MAP.
\end{lemma}
\begin{proof}
For $R>0$ and $0<\alpha<1$ put $w=1$ on $[0,R]$ and
$w(t)=(1-\alpha\log(t/R))_+$ for $t>R$. Let
$K=\overline B(o,R e^{1/\alpha})$ in $M$. The map
$x\mapsto w(d(x,o))\delta_x$ takes values in $\F(K)$ and linearizes
to an operator $S:\F(M)\to\F(K)$ of norm at most $1+\alpha$.
Indeed, for $0<a=d(x,o)\le b=d(y,o)$,
\[
 a|w(a)-w(b)|\le\alpha a\log(b/a)\le\alpha(b-a).
\]
Write the difference as
$w(b)(\delta_y-\delta_x)+(w(b)-w(a))\delta_x$ and use
$b-a\le d(x,y)$. If $a=0$, use $\delta_o=0$.

For a prescribed finite collection of evaluations choose $R$ large
enough so that $S$ fixes them. Approximate them within $\varepsilon$
by a finite-rank contraction $Q$ on $\F(K)$. Denote the inclusion
by $\iota$. Then $\iota QS/(1+\alpha)$ is a finite-rank contraction
on $\F(M)$, and its error on each prescribed $\delta_x$ is bounded by
$(\varepsilon+\alpha d(x,o))/(1+\alpha)$. Let $\alpha$ and
$\varepsilon$ tend to zero. Density of the span of evaluations and
a finite net in each compact set give the assertion.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:hilbert} and \ref{thm:map}]
We may take $M$ closed. Let $K$ be a closed ball in $M$ centred
at $o$, with Nagata parameters $d,c$ as above. Put
$C=1000(c+1)\log_2(d+2)$. Given $\eta>0$, take a finite
$\eta/(C+1)$-net $N$ in $K$ containing $o$. Intersecting covers
with $N$ shows that it has the same Nagata bounds. By
\cite[Theorem~1.2]{Basso}, applied with Banach target $\F(N)$, the
map $x\mapsto\delta_x$ on $N$ extends to a $C$-Lipschitz map
$U:H\to\F(N)$. Comparison with a nearest net point gives
\eqref{eq:approxU}. Proposition~\ref{thm:mainh} and
Lemma~\ref{lem:radial} give the MAP.

For clarity, if $M$ is doubling then so is its completion.
A subset of a doubling space has a doubling bound depending only
on that of the space, by covering a ball with balls of one quarter
the radius and recentering those that meet the subset. The same
covering argument, starting with a slightly larger ball in a dense
subset, works for its closure. Complete doubling spaces have compact
closed balls by iteration of the covering property. For any $s>0$,
balls of radius $s$ about a maximal $s$-separated set cover the space.
Those meeting a given set of diameter less than $s$ have centres
in a ball of radius $2s$, so their number is bounded by doubling.
This gives finite Nagata dimension. Alternatively, in this case
\eqref{eq:approxU} follows directly from \cite[Theorem~1.6]{LeeNaor}.

Every subset of $\R^n$ is doubling, by the usual volume estimate
for disjoint balls. In the Euclidean metric we have therefore proved
the MAP. To obtain the stated sequence choose a dense sequence in
$M$ and approximate the first $j$ evaluations within $1/j$ by a
finite-rank contraction. Uniform boundedness extends convergence
from their linear span to $\F(M)$.
\end{proof}

\section{Arbitrary normed planes and sets with null projections}\label{sec:other}

The Euclidean projection in Section~\ref{sec:map} has norm one
whenever its range is nonzero. We give a second argument in finite
dimensions which specifies a family of subspaces on which one needs
this property. We use Euclidean coordinates for differentiability and
write $\|\cdot\|_X$ for the given norm.

\begin{theorem}\label{thm:planes}
Let $X=(\R^n,\|\cdot\|_X)$ and let $M$ be a nonempty subset of $X$.
Then $\F(M)$ has the MAP in each of the following cases.
\begin{enumerate}
\item Every subspace of $X$ is the range of a contractive
projection. In particular this applies to every Euclidean space and
to every normed space of dimension at most two.
\item The image of $\overline M$ under every coordinate projection
onto two coordinates has planar Lebesgue measure zero. In particular
this applies when $\mathcal H^2(\overline M)=0$.
\end{enumerate}
\end{theorem}

\subsection{The diagonal measure}
By completion and Lemma~\ref{lem:radial} it suffices to treat a
compact set $K$ with base point $o$ and $E=\F(K)$. We may take
$n\ge2$ and $K$ with at least two points. A one-dimensional normed
space embeds isometrically in the Euclidean plane. Use the same
finite tests $L,A$ as in Section~\ref{sec:map} and take the closure
of the secants
\[
            \big(a,b,(b-a)/\|b-a\|_X\big),\qquad a,b\in K,\quad a\ne b .
\]
With this normalization the representation \eqref{eq:sec} holds on
all smooth maps $G:\R^n\to E$ with finite-dimensional image span.
Indeed, the secant quotient now has denominator $\|b-a\|_X$, and
the norm of $\Gamma G$ is exactly the Lipschitz constant of $G|_K$
for the given norm. Keep the notation $\Omega,\Delta,\pi,\sigma$ of
Section~\ref{sec:map}.

Let $\nu$ be the image of $|\pi|\otimes dt$ under
$(a,b,v,h,t)\mapsto x_t=(1-t)a+tb$ for $0\le t\le1$.
Then $\sigma\le\nu$ and $\sigma(K)=|\pi|(\Delta)$.
Write $V_x=V(\nu,x)$ for the decomposability bundle of $\nu$, using
a Borel representative, and $P_x$ for the Euclidean orthogonal
projection onto $V_x$. We use two facts from
\cite[Theorems~1.1(i) and 5.10]{AM}. Each real Lipschitz function
on $\R^n$ is differentiable along $V_x$ at $\nu$-almost every $x$.
If a vector measure $J\ll\nu$ is a normal one-dimensional current,
then $dJ/d\nu(x)\in V_x$ at $\nu$-almost every $x$. Here a vector
measure of finite mass is normal if $\psi\mapsto J(\nabla\psi)$ on
$C_c^\infty(\R^n)$ is a signed measure of finite mass.

\begin{lemma}\label{lem:map-diagonal}
Under either hypothesis of Theorem~\ref{thm:planes}, for every
smooth $G:\R^n\to E$ with finite-dimensional image span,
\[
       \left|\int_\Delta\Gamma G\,d\pi\right|
          \le \int_K\|DG(x)|_{V_x}\|_{X\to E}\,d\sigma(x).
\]
\end{lemma}
\begin{proof}
For $u\in E$ define a vector measure by
\[
 J_u(\xi)=\int_\Omega h(u)\int_0^1 \xi(x_t)\cdot v\,dt\,d\pi .
\]
Its variation in the $X$ norm is bounded by $\|u\|\nu$.
Taking $G=\psi u$ in \eqref{eq:sec} gives
\[
 J_u(\nabla\psi)=\sum_i f_i(u)\bigl(\psi(s_i)-\psi(o)\bigr).
\]
Thus $J_u$ is normal. Its part obtained by restricting the defining
integral to $\|a-b\|_X\ge1/k$ is also normal. Indeed, integration
of $\nabla\psi$ along such a secant gives
$(\psi(b)-\psi(a))/\|b-a\|_X$, so the mass of the boundary is at
most $2k\|u\|\,|\pi|(\Omega)$. The truncated measures converge in
variation to the contribution of $\Omega\setminus\Delta$, with error
at most $\|u\|\,|\pi|(\{0<\|a-b\|_X<1/k\})$. Fields taking values
in $V_x$ form a closed subspace of $L^1(\nu;\R^n)$, the kernel of
multiplication by $I-P_x$. Consequently the off-diagonal density is
tangent. Subtracting from $J_u$ gives
\[
 \frac{dJ_u^\Delta}{d\nu}(x)\in V_x\quad \nu\text{-a.e.},
 \qquad |J_u^\Delta|\le\|u\|\sigma,
\]
where $J_u^\Delta$ denotes the contribution of $\Delta$. In particular
its density with respect to $\sigma$ is tangent $\sigma$-almost
everywhere. We have used no bound uniform in $k$ on the boundary masses.

In case (2) we claim that $\dim V_x\le1$ at $\sigma$-almost every
$x$. For a coordinate projection $q:\R^n\to\R^2$ put
$B=\{x\in K:q(V_x)=\R^2\}$, a Borel set by the rank test. For each
Lipschitz function $f:\R^2\to\R$, the function $f\circ q$ is
differentiable along $V_x$ at $\sigma$-almost every $x\in B$.
Composing with a linear right inverse of $q|_{V_x}$ gives
differentiability of $f$ at $qx$. Thus every such $f$ is
differentiable almost everywhere for $q_\#(\sigma\!\restriction_B)$.
By De Philippis and Rindler \cite[Theorem~1.14]{DPR} this measure
is absolutely continuous with respect to planar Lebesgue measure.
It is supported on the null set $qK$, so $\sigma(B)=0$. Taking all
coordinate pairs proves the claim.

In either case, $V_x$ admits a contractive projection in $X$ for
$\sigma$-almost every $x$. For a line this follows by taking a
norming functional of a unit generator. For $\tau>0$ we can choose
Borel projections $Q_x$ onto $V_x$ with $\|Q_x\|_{X\to X}\le1+\tau$
almost everywhere. Indeed, for a matrix $A$ put
\[
                   Q_x(A)=P_x+P_x A(I-P_x).
\]
These are projections onto $V_x$ and every such projection occurs
by taking $A$ equal to it. Use the first rational matrix giving the
required bound, and take $A=0$ if none exists.

Write $G=\sum_l\psi_l u_l$. The density of $J_{u_l}^\Delta$ is fixed
by $Q_x$. Pairing with bounded Borel fields on $K$ gives
\[
 \int_\Delta h(DG(a)v)\,d\pi
 =\sum_l J_{u_l}^\Delta(\nabla\psi_l)
 =\sum_l J_{u_l}^\Delta(Q_x^*\nabla\psi_l)
 =\int_\Delta h(DG(a)Q_a v)\,d\pi ,
\]
where $Q_x^*$ is the transpose in Euclidean coordinates. Since
$\|v\|_X=1$, the desired estimate follows on letting $\tau\downarrow0$.
\end{proof}

\subsection{Approximation in the measured directions}

In this subsection all Lipschitz constants and derivative norms use
$\|\cdot\|_X$, while the smoothing radii and distances to $K$ use
Euclidean length. Distances between orthogonal projections are
measured in Euclidean operator norm. Fix $b_X\ge1$ with
$b_X^{-1}|z|\le\|z\|_X\le b_X|z|$. Write $C_X$ for a fixed extension
bound from finite subsets of $X$ into Banach spaces, available by
\cite[Theorem~1.6]{LeeNaor} and doubling.

\begin{lemma}\label{lem:map-smoothing}
There are smooth maps $G_j:\R^n\to E$, each with finite-dimensional
image span, such that
\begin{equation}\label{eq:map-approx}
 \sup_j\Lip(G_j)<\infty,\qquad
 \sup_{x\in K}\|G_j(x)-\delta_x\|\longrightarrow0,\qquad
 \int_K\bigl(\|DG_j(x)|_{V_x}\|-1\bigr)_+\,d\sigma(x)\longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
The function $d_K(z)=\operatorname{dist}(z,K)$ is Lipschitz and attains its
minimum at each point of $K$. Wherever its differential along $V_x$ exists
at $x\in K$, that differential vanishes. Since $\sigma\le\nu$, the
differentiability theorem gives
\begin{equation}\label{eq:map-distance}
     \sup_{v\in V_x,\, |v|\le r}d_K(x+v)=o_x(r)
               \qquad\text{for $\sigma$-almost every $x$.}
\end{equation}
Fix $0<\varepsilon<1$. There are finitely many pairwise disjoint compact sets $K_i\subset K$
and subspaces $W_i$ of $\R^n$ such that
\[
 \sigma(K\setminus\textstyle\bigcup_i K_i)<\varepsilon,\qquad
 \|P_x-P_{W_i}\|\le\varepsilon\quad(x\in K_i),
\]
and the left side of \eqref{eq:map-distance} is at most $\varepsilon r$
on their union for all sufficiently small dyadic $r$. To see this,
apply Egoroff's theorem along the dyadic radii. The suprema are measurable
because $P_x$ maps a fixed countable dense subset of the Euclidean unit ball
onto a dense subset of the unit ball of $V_x$. Partition the remaining set
using a finite $\varepsilon$-net of orthogonal projections, and take compact
subsets of its finitely many pieces by inner regularity. For $x\in K_i$ and
$w\in W_i$ with $|w|\le r$, comparison with $P_xw$ then gives
\begin{equation}\label{eq:map-tube}
                       d_K(x+w)\le2\varepsilon r .
\end{equation}
Choose smooth cutoffs $0\le\chi_i\le1$ with disjoint compact supports
that equal one near the respective $K_i$.

Take a sufficiently small dyadic $r\le\varepsilon$, put $\eta=\varepsilon r$,
and choose a finite $\eta$-net $N\subset K$ containing $o$.
Extend $p\mapsto\delta_p$ on $N$ to a $C_X$-Lipschitz map
$H:X\to\F(N)$. Write $b(z)=\delta_z$ in $\F(X,o)$. Using the
isometric inclusions $\F(N)\subset E\subset\F(X,o)$ and comparing
with a nearest net point gives
\begin{equation}\label{eq:map-net}
              \|H(z)-b(z)\|\le b_X(C_X+1)(d_K(z)+\eta).
\end{equation}

Let $\phi_\eta$ be a smooth nonnegative probability kernel of support radius
$\eta$ on $\R^n$. On each $W_i$ use a smooth probability kernel $\rho_{i,r}$
of support radius $r$, obtained by scaling so that
$\|\partial_e\rho_{i,r}\|_1\le c_n/r$ for every Euclidean unit vector $e\in W_i$. When
$W_i=\{0\}$ use the point mass at zero. Set
\[
      H_*=H*\phi_\eta,\qquad H_i=H_* *_{W_i}\rho_{i,r},\qquad
      b_i=(b*\phi_\eta)*_{W_i}\rho_{i,r}.
\]
The convolutions are Bochner integrals. The three maps are smooth,
with Lipschitz constants at most $C_X$, $C_X$ and $1$, respectively.
If $x\in K_i$, $w\in W_i$, $|w|\le r$ and $|y|\le\eta$, then
$d_K(x-w-y)\le2\varepsilon r+\eta$ by \eqref{eq:map-tube}.
Consequently \eqref{eq:map-net} bounds $\|H-b\|$ by
$4b_X(C_X+1)\varepsilon r$ on the integration region. For a Euclidean unit vector $e\in W_i$,
differentiating the $W_i$-kernel gives
\[
 \|DH_i(x)e-Db_i(x)e\|
 \le 4b_X(C_X+1)\varepsilon r\,\|\partial_e\rho_{i,r}\|_1
 \le 4c_nb_X(C_X+1)\varepsilon .
\]
For $v\in V_x$ with $\|v\|_X=1$, put $w=P_{W_i}v$. Then
$|w|\le b_X$ and $\|v-w\|_X\le b_X^2\varepsilon$. Since
$\|Db_i(x)w\|\le\|w\|_X$, we obtain
\begin{align*}
 \|DH_i(x)v\|
 &\le \|w\|_X + 4c_nb_X^2(C_X+1)\varepsilon+C_X\|v-w\|_X\\
 &\le 1 + c'_X\varepsilon,\qquad
 c'_X=(4c_n+1)b_X^2(C_X+1).
\end{align*}
This also applies if $W_i=\{0\}$, with the term involving the kernel
derivative omitted.

Finally set $G=H_*+\sum_i\chi_i(H_i-H_*)$, which takes values in $\F(N)$.
Since $\|H_i-H_*\|_\infty\le b_X C_X r$, the product rule gives
\[
 \Lip(G)\le C_X+b_X C_X r\sum_i\Lip(\chi_i)\le C_X+1
\]
after choosing $r$ small enough. Here the terms in which the cutoffs are
undifferentiated form a convex combination of derivatives. We have
$DG=DH_i$ on $K_i$ and
$\sup_K\|G-b\|\le b_X(C_X+1)\eta+b_X C_X(\eta+r)$. Hence
\[
 \int_K(\|DG(x)|_{V_x}\|-1)_+\,d\sigma(x)
 \le c'_X\varepsilon\sigma(K)+C_X\varepsilon .
\]
Letting $\varepsilon$ decrease to zero proves \eqref{eq:map-approx}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:planes}]
For compact $K$, apply \eqref{eq:sec} to the maps in
Lemma~\ref{lem:map-smoothing}. On $\Omega\setminus\Delta$ their secant
quotients are uniformly bounded and converge pointwise to
$h(\delta_b-\delta_a)/\|b-a\|_X$, of modulus at most one. On $\Delta$,
Lemma~\ref{lem:map-diagonal} and \eqref{eq:map-approx} bound the absolute
value of the integral by $\sigma(K)+o(1)$. Dominated convergence thus gives
\[
 |L(\delta)|=\lim_j|L(G_j|_K)|
 \le |\pi|(\Omega\setminus\Delta)+\sigma(K)
 =|\pi|(\Omega)\le A .
\]
The finite-test criterion yields the MAP for $E$. This proves the
theorem by the initial reduction. For the last assertion of (2) use
that coordinate projections are Lipschitz.
\end{proof}

\section{A space of martingale differences}\label{sec:tree}

We turn to the dual obstruction. The tree and polynomial labels
below are adapted from \cite[Lemma~2]{LS}. We give the construction
in full, as the two kinds of martingale differences will play
different roles in the realization on the square.

For each $n\ge1$ let $\mathcal T_n$ be the full binary tree of depth
$n$. Its vertices are the binary words of length at most $n$, with
root the empty word. Order the vertices recursively by taking the
left subtree, then the right subtree, then the root. Put
\[
 q_j=2^{10+2j}\qquad(j\ge0).
\]
On a finite probability space $\Omega_n$ take independent coordinates
$a_v,b_v$, uniform on the field of order $q_{|v|}$ for $v\in\mathcal T_n$.
We use the full product with uniform measure and read $a_v$ immediately
before $b_v$ in the indicated order of the vertices.

A martingale difference at a given coordinate is a
function of the preceding coordinates and that coordinate, of mean
zero in the latter for every choice of the preceding ones. Denote by
$H_n$ the sum of the difference spaces at the $a_v$ and by $Z_n$ the
corresponding sum at the $b_v$. Thus
\begin{equation}\label{split}
 L^2(\Omega_n)=\R\ind\oplus H_n\oplus Z_n
\end{equation}
orthogonally, by taking successive conditional expectations.
We give both spaces the supremum norm and put
\[
 H=\Big(\bigoplus_{n\ge1}H_n\Big)_{\ell_\infty},\qquad
 \Omega=\bigsqcup_{n\ge1}\Omega_n.
\]
We regard elements of $H$ as bounded functions on $\Omega$. Write
$\E_n$ for expectation on $\Omega_n$.

\begin{theorem}\label{tree}
The space $H$ fails the AP.
\end{theorem}

We first describe the functions used to test finite-rank operators.
All choices at a given depth will be the same in every tree.
In particular, the polynomial assignments below can be fixed in
advance on the full sets of possible child labels, independently of
the heights of the trees.
A missing vertex has a special label $*$.
Starting with the leaves, assign a label to each vertex $v$ at depth
$j$ as follows. For each possible ordered pair $c$ of child labels
choose a distinct polynomial $P_c$ of degree at most $12$ over the
field of order $q_j$. There are at most
\[
 (q_{j+1}^4+1)^2=((4q_j)^4+1)^2<q_j^{13}
\]
pairs, so this is possible. With $c$ the pair of labels at $v0,v1$,
use the label
\[
 B_v=(a_v,b_v,P_c(a_v),P_c(b_v)).
\]
In particular a leaf uses $c=(*,*)$. Write $r_v$ for a fixed balanced
sign of $a_v$ (equal to $1$ on half of the field and $-1$ on the rest)
using the same sign function in all trees containing $v$, and
set $r_v=0$ at missing vertices. Define lists for all words,
including missing vertices, by
\[
 s_\varnothing=(),\qquad s_{v0}=s_v,\qquad
 s_{v1}=(s_v,B_{v0}),
\]
where the last operation appends one label. For a present vertex $v$
the list $s_v$ uses only coordinates strictly preceding $a_v$.
For each possible list $s$ put
\[
 f_{v,s}=\ind_{\{s_v=s\}} r_v\in H,\qquad
 K_v(x,y)=\sum_s f_{v,s}(x) f_{v,s}(y).
\]
The sum is finite for fixed $v$. In particular $K_v$ vanishes if
$v$ is missing in either tree. Put
\[
 A_j=2^{-j}\sum_{|v|=j}K_v,\qquad
 L_v=K_v-\tfrac12(K_{v0}+K_{v1}).
\]

For a kernel $B$ on $\Omega\times\Omega_n$ with columns
$B(\cdot,y)\in H$ and a bounded operator $T$ on $H$, write
\[
 \Phi_n(T,B)=\E_{n,y}\big[(T B(\cdot,y))_n(y)\big].
\]
The subscript on the output denotes restriction to $\Omega_n$.
We use the same notation for kernels restricted in their second
variable.
If $B(x,y)=u(x)z(y)$ with $u\in H$ and $z\in Z_n$, then
$\Phi_n(T,B)=0$ by \eqref{split}.

\begin{lemma}\label{correct}
For each $j\ge0$ there is a finite set $\mathcal B_j\subset 8B_H$
such that for all $n>j$ and all bounded $T$ on $H$,
\begin{equation}\label{step}
 |\Phi_n(T,A_j-A_{j+1})|
 \le 2^{-j}\max_{u\in\mathcal B_j}\|Tu\|.
\end{equation}
\end{lemma}

\begin{proof}
We replace $\sum_{|v|=j}L_v$ by a kernel $R$ without changing its
pairing with $T$. Fix $x\in\Omega_l$, $y\in\Omega_n$, where $n>j$.
For $l<j$ keep $R=0$. Otherwise start with $R=0$ and visit the
vertices of the tree truncated at level $j$ in the order above.
At $v$ of depth $i$ let $c,c'$ be the pairs of child labels in
the two original trees. If $c=c'$ put $D=\varnothing$. Otherwise
let $D$ be the set of roots of $P_c-P_{c'}$, so $|D|\le12$.
On the field of order $q_i$ define
\[
 d_D(t)=
 \begin{cases}
 1 & t\in D,\\
 -|D|/(q_i-|D|) & t\notin D.
 \end{cases}
\]
This function has mean zero. Replace $R$ by
\begin{equation}\label{update}
 mR+e,\quad
 m=1-d_D(a_v(x))d_D(b_v(y)),\qquad
 e=\begin{cases} L_v(x,y)& i=j,\\ 0&i<j.\end{cases}
\end{equation}

The difference between this update and $R+e$ is a finite sum of
terms $u(x)z(y)$ with $u\in H$ and $z\in Z_n$. To see this,
fix $c,c'$ and restrict to the corresponding two label events.
The previous value of $R$ uses only finitely many tests of labels,
coordinates and signs. All of them involve vertices strictly
preceding $v$ in the two full trees, as do the child labels at $v$.
Expanding over the possible outcomes of these tests gives a finite
sum of products $\alpha(x)\beta(y)$, with the factor
$\ind_{\{l\ge j\}}$ included in $\alpha$. The correction on this
pair of label events is a sum of products of the form
\[
 -\big(\alpha(x)d_D(a_v(x))\big)
  \big(\beta(y)d_D(b_v(y))\big),
\]
interpreted as zero on components with $l<j$. The first factor
is a martingale difference at $a_v$ on each relevant component,
and the second is a difference at $b_v$ on $\Omega_n$. Thus all columns
remain in $H$ and the pairing is unchanged by the corrections.
The possible columns, as $n>j$ and $y$ vary, form a finite set.
Indeed the rule uses on the $y$ side only labels, coordinates and
signs through depth $j+1$, each taking values in a fixed finite set.

We bound $R$. Call the event $c\ne c'$ and $B_v(x)=B_v(y)$ a
collision. In this case $a_v(x)$ and $b_v(y)$ both belong to $D$,
so $m=0$. In all cases
\[
 0\le m\le 1+12/(q_i-12)\le 1+24/q_i.
\]
For each tree keep a list of the labels of completed subtrees.
At depth $j$ append the label of the vertex. At smaller depths
replace the last two entries by the label of their parent.
Thus just before a depth $j$ step the lists are $s_v(x)$ and
$s_v(y)$, as follows recursively from the order of the visits.

Assign the bound $4$ to equal lists and $6$ to unequal lists.
Write $B,B'$ for the bounds before and after the step. We claim
\[
 mB+|e|\le (1+24/q_i)B'.
\]
A collision gives this immediately. Without a collision, unequal
lists stay unequal and $e=0$. In fact at a depth $j$ step the
unequal prefixes kill all three kernels in $L_v$. At a merge,
different final pairs can produce equal labels only by a collision.
If equal lists become unequal, use $|e|\le2$. Finally, if equal
lists stay equal at depth $j$ without a collision, both the vertex
labels and the child pairs agree. Since $n>j$, both children must
then be present on both sides. All three kernels in $L_v$ equal
one, so $e=0$. At an earlier depth $e=0$ by definition.

In particular, when $l=j<n$, agreement of the new labels at
depth $j$ forces a collision, since just one of the child pairs
is $(*,*)$. This is where the missing label is used.
The step inequality bounds $|R|$ after each visit by the bound
for the current lists times the product of the factors $1+24/q_i$
over all visits so far. Hence
\[
 |R|\le 6\exp\Big(24\sum_{i\ge0}2^i/q_i\Big)<8 .
\]
Taking for $\mathcal B_j$ the possible final columns, together
with zero, proves \eqref{step}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tree}]
For a finite-rank operator $T$ on $H$ we have
\begin{equation}\label{last}
 \lim_{n\to\infty}\Phi_n(T,A_n)=0 .
\end{equation}
It suffices to take $Tf=\varphi(f)w$ with $\varphi\in H^*$ and
$w\in H$. In this case
\[
 \Phi_n(T,A_n)=\E_{n,y}\left[w_n(y)\,2^{-n}
 \sum_{|v|=n}r_v(y)\varphi(f_{v,s_v(y)})\right].
\]
The summands inside the sum are martingale differences at distinct
coordinates $a_v$ on $\Omega_n$, bounded by $\|\varphi\|$. The
absolute value of the expectation is therefore at most
$2^{-n/2}\|w\|\|\varphi\|$ by orthogonality. In particular,
\eqref{last} allows $\varphi$ to act on all the components at once.

Write $r=r_\varnothing$. We have $\Phi_n(I,A_0)=1$ and
$\Phi_n(I,A_j-A_{j+1})=0$ for $j<n$, since all the corresponding
kernels $K_v$ have diagonal equal to one on $\Omega_n$. Hence
\[
 1\le \|(I-T)r\|+\sum_{j=0}^{n-1}2^{-j}
                 \max_{u\in\mathcal B_j}\|(I-T)u\|
      +|\Phi_n(T,A_n)|.
\]
The set
\[
 \{0,r\}\ \cup\ \bigcup_{j\ge0}2^{-j/2}\mathcal B_j
\]
is compact. Letting $n$ tend to infinity shows that every finite-rank
$T$ has uniform error on this set at least
$(1+\sum_{j\ge0}2^{-j/2})^{-1}$. This proves the theorem.
\end{proof}

\begin{corollary}\label{level}
If $T$ is a finite-rank operator on $H$, then
\[
 \limsup_{n\to\infty}|\Phi_n(T,A_j)|\le 16\cdot 2^{-j}\|T\|.
\]
Consequently, for each $j\ge0$,
\[
   \max_{|v|=j,\,s}\|Tf_{v,s}-f_{v,s}\|
       \ge 1-16\cdot 2^{-j}\|T\| .
\]
\end{corollary}
\begin{proof}
Telescope from $j$ to $n$ using \eqref{step} and
$\mathcal B_i\subset 8B_H$. This gives
\[
  |\Phi_n(T,A_j)|\le |\Phi_n(T,A_n)|
              +8\|T\|\sum_{i=j}^{n-1}2^{-i}.
\]
Apply \eqref{last}. For $n\ge j$ we have $\Phi_n(I,A_j)=1$.
Moreover $|\Phi_n(I-T,A_j)|$ is at most the maximum of the errors
on the displayed functions, since for each $y$ and $v$ only one
list contributes.
\end{proof}

\section{Lipschitz functions on the square}\label{sec:square}

Give $Q=[0,1]^2$ the maximum distance and Lebesgue probability
measure. We write $\partial_1,\partial_2$ for the partial derivatives
defined almost everywhere. In particular
$\|\partial_i h\|_\infty\le\|h\|_{\Lip}$ for $h\in\Lip_0(Q)$.

\begin{lemma}\label{real}
For every $n$ there are operators
\[
 U_n:H_n\longrightarrow\Lip_0(Q),\qquad
 W_n:\Lip_0(Q)\longrightarrow H_n
\]
with $\|U_n\|\le2$, $\|W_n\|\le4$ and $W_nU_n=I$.
\end{lemma}

\begin{proof}
Fix $n$. Number the coordinates in order from $1$ to $k$, denote
their cardinalities by $p_i$, and set $\nu_i=1$ for an $a$-coordinate
and $\nu_i=2$ for a $b$-coordinate. We identify the values of the
$i$th coordinate with $0,\ldots,p_i-1$ in any fixed order.

We first show that for every $0<\epsilon<1/2$ there are a map
$\omega:Q\to\Omega_n$ with uniform distribution and a linear
$U:H_n\to\Lip_0(Q)$ of norm at most two such that
\begin{align}
 \|\partial_1 Uf-f\circ\omega\|_1
     &\le\epsilon\|f\|_\infty \qquad(f\in H_n),\label{horiz}\\
 \left|\int_Q (g\circ\omega)\partial_1 h\right|
     &\le\epsilon\|g\|_\infty\|h\|_{\Lip}
          \qquad(g\in Z_n,\ h\in\Lip_0(Q)).\label{vert}
\end{align}

On the circle $\R/\mathbb Z$ put $d_i(t)=\lfloor p_i\{t\}\rfloor$,
where $\{t\}$ denotes the fractional part. Choose powers of two
$N_i$ with $N_{i+1}$ a multiple of $p_iN_i$, and set
\[
 t_i=N_i x_{\nu_i}\pmod 1,\qquad
 \omega(x)=(d_i(t_i))_{i=1}^k.
\]
The digits are independent and uniform, since on either axis they
read disjoint blocks of binary digits. We shall be free to increase
the ratios $N_{i+1}/N_i$.

Regard functions on $\Omega_n$ as step functions on the $k$-torus
by applying the $d_i$ in the respective variables. Let $S$ be
convolution on this torus with a product of smooth nonnegative
probability densities supported sufficiently near zero. For every
function $f$ on $\Omega_n$,
\begin{equation}\label{smooth}
 \|(Sf)(t_1,\ldots,t_k)-f\circ\omega\|_{L^1(Q)}
       \le(\epsilon/2)\|f\|_\infty .
\end{equation}
Indeed, outside the union of narrow strips about the digit boundaries
there is equality of the two functions. Each individual $t_i$
is uniform, so the measure of this union can be made less than
$\epsilon/4$ independently of the frequencies.

Write $D_i f$ for the difference between the conditional expectations
given the first $i$ and the first $i-1$ coordinates. For $f\in H_n$
we have $f=\sum_{\nu_i=1}D_i f$. The function $S D_i f$ depends only
on the first $i$ variables and has integral zero in the last of these.
Let $P_i f$ be its periodic primitive in that variable obtained by
integrating from zero. Define
\[
 (Uf)(x)=\sum_{\nu_i=1} N_i^{-1}(P_i f)(t_1,\ldots,t_i),
\]
subtracting the value at zero if necessary. The derivatives arising
from the last variables sum to $(Sf)(t_1,\ldots,t_k)$ in the first
direction and to zero in the second. The other terms in either
derivative have total absolute value bounded by
\[
 C\|f\|_\infty\sum_{i=1}^k\sum_{l<i} N_l/N_i .
\]
Here $C$ depends only on the finite product and the smoothing
kernels, by boundedness of the derivatives of the primitives.
Choose the ratios so large that the last bound is at most
$(\epsilon/2)\|f\|_\infty$. Since $S$ is a contraction for the
supremum norm, the sum of the two absolute partial derivatives
is at most $(1+\epsilon)\|f\|_\infty$. This proves the norm estimate
and \eqref{horiz} by \eqref{smooth}.

For \eqref{vert} take first one summand $D_i g$ with $\nu_i=2$.
Partition the first axis at the digit boundaries of the earlier
horizontal coordinates. There are at most
$1+\sum_{l<i}p_lN_l$ intervals. On each interval $(a,b)$
the function $(D_i g)\circ\omega$ depends only on $x_2$.
Integrating $\partial_1 h$ there gives $h(b,x_2)-h(a,x_2)$
for almost all $x_2$. On each interval of length $1/N_i$
of the regular partition of the second axis the earlier vertical
digits are constant up to endpoints, and the current digit runs
through all its values equally. The multiplier therefore has mean
zero there. Subtract the value of $h(b,\cdot)-h(a,\cdot)$ at
the left endpoint of each such interval. The error from this
constant is at most $2\|h\|_{\Lip}/N_i$. Since
$\|D_i g\|_\infty\le2\|g\|_\infty$, the absolute integral for
this summand is bounded by
\[
 4\|g\|_\infty\|h\|_{\Lip}
       \big(1+\sum_{l<i}p_lN_l\big)/N_i .
\]
Taking $N_1$ and the successive ratios sufficiently large proves
\eqref{vert} after summation. These choices preserve \eqref{horiz}.

Let $M=|\Omega_n|$ and take $M\epsilon\le1/100$.
Let $Vh$ on $\Omega_n$ be the average of $\partial_1h$ on each
corresponding atom of $\omega$. Then $\|V\|\le1$ and
$\|VUf-f\|_\infty\le M\epsilon\|f\|_\infty$ by \eqref{horiz}.
Denote the orthogonal projections in \eqref{split} by
$P_0,P_H,P_Z$. By \eqref{vert}, applied to $g=P_ZVh$,
\[
 M^{-1}\|g\|_\infty^2\le\E_n g^2
   =\E_n(gVh)\le\epsilon\|g\|_\infty\|h\|_{\Lip}.
\]
Thus $\|P_ZV\|\le M\epsilon$. Since $P_HV=V-P_0V-P_ZV$,
\[
 \|P_HV\|\le 2+M\epsilon,\qquad
 \|P_HVU-I_{H_n}\|\le 4M\epsilon .
\]
For the latter estimate use $P_0 f=0$ and $\|U\|\le2$.
As $4M\epsilon<1$, the operator $P_HVU$ on $H_n$ is invertible.
Take $U_n=U$ and $W_n=(P_HVU)^{-1}P_HV$. Then $W_nU_n=I$ and
$\|W_n\|\le(2+M\epsilon)/(1-4M\epsilon)<4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{square}]
We give operators $J:H\to\Lip_0(Q)$ and $W:\Lip_0(Q)\to H$
with $WJ=I$, $\|J\|\le8$ and $\|W\|\le4$.
Put $c_n=(2^{-n},0)$, $l_n=2^{-n}/16$ and $Q_n=c_n+l_n Q$.
The relative open $l_n$-neighbourhoods of these squares are disjoint
and omit zero. Let $\pi_n$ clamp each coordinate to the corresponding
interval of $Q_n$. For $f=(f_n)\in H$ set
\[
 Jf(x)=\sum_{n\ge1}
 \left(1-\frac{\dist_\infty(x,Q_n)}{l_n}\right)_+
 l_n (U_n f_n)\left(\frac{\pi_n(x)-c_n}{l_n}\right).
\]
Each summand has Lipschitz constant at most $4\|f\|$ by the product
estimate and the fact that $\operatorname{diam}Q=1$.
At most two summands contribute to any difference. Define
\[
 (Wh)_n=W_n\left(x\longmapsto
           \frac{h(c_n+l_n x)-h(c_n)}{l_n}\right).
\]
The bounds and $WJ=I$ now follow from Lemma~\ref{real}.
If $\Lip_0(Q)$ had the AP, applying its approximants to the
$J$-image of a compact set and composing with $W$ would give
the AP of $H$, contrary to Theorem~\ref{tree}. Any two norms on
the plane induce equivalent Lipschitz norms on $Q$, and the AP
is invariant under isomorphisms by conjugation.
\end{proof}

\begin{corollary}\label{cor:dim}
For a real normed space $X$, the space $\Lip_0(X)$ has the AP
if and only if $\dim X\le1$.
\end{corollary}
\begin{proof}
If $\dim X\ge2$, take two linearly independent vectors and extend
their coordinate functionals on the plane to $X$ by Hahn--Banach.
Clamping the two coordinates to $[0,1]$ gives a Lipschitz map
$X\to Q$ which is a left inverse to the linear parametrization
of the corresponding parallelogram restricted to $Q$. Composition
with these two pointed maps makes $\Lip_0(Q)$ isomorphic to a
complemented subspace of $\Lip_0(X)$. Apply Theorem~\ref{square}.
In dimension one differentiation identifies $\Lip_0(\R)$
isometrically with $L^\infty(\R)$. A finite family of bounded
functions can be approximated in essential supremum norm by
simple functions on a common finite partition. The space of
these simple functions is the range of a contractive projection,
obtained by averaging on a subset of positive finite measure
of each non-null cell. This gives the MAP by taking finite nets
of compact sets. Dimension zero is immediate.
\end{proof}

\begin{corollary}\label{bad}
There are finitely many functions $g_1,\ldots,g_m$ on $Q$ with
$g_i(0)=0$ and $\|g_i\|_{\Lip(d_\infty)}\le1$ such that, for
$d=d_\infty$ and for $d=d_2$, every finite-rank operator $S$ on
$\Lip_0(Q,d)$ with $\|S\|\le2$ satisfies
\[
              \max_i\|Sg_i-g_i\|_{\Lip(d)}\ge 1/64 .
\]
\end{corollary}
\begin{proof}
Use all the functions $Jf_{v,s}/8$ at depth $13$. For either metric
$\|J\|\le8$ and $\|W\|\le4\sqrt2$, by
$d_\infty\le d_2\le\sqrt2\,d_\infty$. Thus $\|WSJ\|\le64\sqrt2$.
The estimate of Corollary~\ref{level} shows that some $f=f_{v,s}$
at this depth satisfies
\[
 \|WSJf-f\|\ge 1-16\cdot64\sqrt2\cdot2^{-13}\ge 3/4 .
\]
Since $WJ=I$, the corresponding error on $Jf/8$ is at least
$3/(128\sqrt2)>1/64$.
\end{proof}

\section{Lipschitz graphs and two additional variables}\label{sec:graph}

The test in Corollary~\ref{bad} takes place in the Lipschitz norm.
In a free space the MAP would give small uniform errors on a compact
set of evaluations, with no bound tending to zero for the Lipschitz
constant of the error. To pass between these two estimates we use a
translation in a direction that depends on the function being tested.

Fix the family in Corollary~\ref{bad}, and put $g_{m+1}=g_{m+2}=0$.
Choose Euclidean unit vectors $a_1,\ldots,a_{m+2}$ in $\R^2$, no
two parallel, with $a_{m+1}=(1,0)$ and $a_{m+2}=(0,1)$. Write
\[
 c=\max_{i\ne j}|\langle a_i,a_j\rangle|<1,\qquad
 B=[0,1]^2,\qquad A=[1/4,3/4]^2.
\]
We distinguish the two copies $B$ and $Q$ of the square. For either
of the metrics $d$ in Corollary~\ref{bad} put $E=\F(Q,d)$ and
regard the $g_i$ also as functionals on $E$.

\begin{lemma}\label{lem:translation}
Let $0<b\le1$ and $D\ge3$. Give $Y=\R^2\oplus E$ a norm equivalent
to the product norm, such that
\begin{align}
  \|(h,u)\|_Y&\ge\max\big\{\|u\|_E,
      \max_i|\langle a_i,h\rangle+b g_i(u)|\big\},\label{eq:testnorm}\\
  \|(0,\delta_x-\delta_y)\|_Y&\le\tfrac32 d(x,y)
                \qquad(x,y\in Q).\label{eq:slice}
\end{align}
Let $\rho$ be the distance on $B\times Q$ induced by
$F(w,x)=(w,\delta_x)$ in $Y$. Suppose that, for $t=d(x,y)$,
$0<t\le1/(4D)$ and every $i$, we have
\begin{equation}\label{eq:exposure}
 \|(\pm Dt a_i,\delta_x-\delta_y)\|_Y
             = Dt\pm b(g_i(x)-g_i(y)).
\end{equation}
Then $\F(B\times Q,\rho)$ fails the $(1+\eta)$-BAP for
$\eta=b/(1024D)$.
\end{lemma}

\begin{proof}
The parameter set with metric $\rho$ is compact. Suppose its free
space, based at $(0,0)$, has the $(1+\eta)$-BAP. Approximate the
identity on the compact set of evaluations within $\eta/4$ and
compose with the linearization of $F$. This gives a map $G$ into
$Y$ with finite-dimensional image span such that
\[
           \Lip_\rho(G)\le1+\eta,\qquad \|G-F\|_\infty\le\eta/4 .
\]
Writing $|A|$ for area, set
\[
  (k(x),u(x))=\frac1{|A|}\int_A\big(G(w,x)-(w,0)\big)\,dw .
\]
This map has finite-dimensional image span. From \eqref{eq:testnorm}
and \eqref{eq:slice}, the map $\delta_x\mapsto u(x)-u(0)$ induces
a finite-rank operator $T:E\to E$ with
$\|T\|\le\frac32(1+\eta)\le2$.

For $\|h\|_\infty\le1/4$ we have $A+h\subset B$ and
\begin{equation}\label{translate}
 \left\|\frac1{|A|}\int_A\big(G(w+h,x)-G(w,x)\big)\,dw-(h,0)\right\|_Y
       \le \frac\eta4\,\frac{|(A+h)\mathbin\triangle A|}{|A|}
       \le \eta\|h\|_1 .
\end{equation}
Indeed, subtracting the corresponding integral for $F$ leaves
integrals of $G-F$ over the two parts of the symmetric difference.
Translate the square one coordinate at a time for the last bound.

Fix $x,y$ with $0<t=d(x,y)\le1/(4D)$, and abbreviate differences
at $x,y$ by $\Delta$. For $h=\pm Dt a_i$, average
$G(w+h,x)-G(w,y)$ over $A$. By \eqref{eq:exposure} and
\eqref{translate},
\[
 \|(h+\Delta k,\Delta u)\|_Y
    \le (1+\eta)(Dt\pm b\Delta g_i)+\sqrt2\,\eta Dt .
\]
Apply the $i$th functional in \eqref{eq:testnorm} with the respective
sign and subtract $Dt$. The two choices give
\[
 |\langle a_i,\Delta k\rangle+b(g_i(\Delta u)-\Delta g_i)|
       \le \eta(D+b+\sqrt2 D)t\le3\eta Dt .
\]
The two zero functions imply $|\Delta k|\le3\sqrt2\,\eta Dt$.
As $(T^*g_i)(x)-(T^*g_i)(y)=g_i(\Delta u)$, it follows that
\[
    |(T^*g_i-g_i)(x)-(T^*g_i-g_i)(y)|
               \le (8\eta D/b)t=t/128 .
\]
Subdivide the straight segment between any two points in $Q$ into
pieces of $d$-length at most $1/(4D)$. Their lengths sum to the
original distance for either norm. Thus
$\|T^*g_i-g_i\|_{\Lip(d)}\le1/128$ for every $i$, contrary to
Corollary~\ref{bad} applied to $S=T^*$.
\end{proof}

\subsection{The maximum norm}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $d=d_\infty$, $b=1$ and $D=3/(1-c)$. Give $Y$ the norm
\[
 \|(h,u)\|_Y=\max\left\{\|u\|_E,\ \max_{1\le i\le m+2}
              |\langle a_i,h\rangle+g_i(u)|\right\}.
\]
The two zero functions give equivalence to the product norm.
The slice in \eqref{eq:slice} is isometric. For
$h=\pm Dt a_i$ the $i$th absolute value at
$(h,\delta_x-\delta_y)$ is at least $(D-1)t$. All the others
are at most $(cD+1)t<(D-1)t$, which proves \eqref{eq:exposure}.

The metric $\rho$ is exactly the maximum distance on the graph
\[
 M=\left\{\left(w,x,\big(\langle a_i,w\rangle+g_i(x)\big)_{i=1}^m
              \right):w\in B,\ x\in Q\right\}\subset\R^{m+4}.
\]
Here the first two coordinates account for $i=m+1,m+2$.
Apply Lemma~\ref{lem:translation} and then Theorem~\ref{thm:map}
for the Euclidean metric on $M$.
\end{proof}

\begin{corollary}\label{cor:largep}
For the set $M$ of Theorem~\ref{main}, $\F(M,d_p)$ fails the MAP
whenever $N^{1/p}\le1+\eta$. In particular this holds for all
sufficiently large finite $p$.
\end{corollary}
\begin{proof}
The inequalities $d_\infty\le d_p\le N^{1/p}d_\infty$ give an
isomorphism of the two free spaces of distortion at most $N^{1/p}$.
Conjugating finite-rank contractions approximating the identity for
$d_p$ would give the $(1+\eta)$-BAP for $d_\infty$.
\end{proof}

\subsection{Smooth norms close to the Euclidean norm}

\begin{proof}[Proof of Theorem~\ref{thm:close}]
Now take $d=d_2$. Choose any $\tau>0$ with $m\tau^2\le1/4$.
Set $N=m+4$ and fix the graph
\[
  K_\tau=\{(w,x,\tau(g_i(x))_{i=1}^m): w\in B,\ x\in Q\}
                         \subset\R^2\oplus\R^2\oplus\R^m .
\]
Its defining function has Euclidean Lipschitz constant at most
$\tau\sqrt m$. For $0<s<1/2$ and $z=(h,x,t)$ in the ambient space
write $t_{m+1}=t_{m+2}=0$, and put
\[
 \begin{split}
 q_s(z)&=\big((1-s)^2|h|^2+|x|^2+|t|^2\big)^{1/2},\\
 L_{i,s}(z)&=\langle a_i,h\rangle+s t_i,\qquad
 p_s^0(z)=\max\{q_s(z),\max_{1\le i\le m+2}|L_{i,s}(z)|\}.
 \end{split}
\]
Cauchy--Schwarz gives
\begin{equation}\label{eq:almosteuclidean}
              (1-s)|z|\le p_s^0(z)\le\sqrt{1+s^2}\,|z|.
\end{equation}

Take $b=s\tau$ and give $Y$ the norm
\[
 \|(h,u)\|_Y=\max\left\{
  \Big((1-s)^2|h|^2+\|u\|_E^2+\tau^2\sum_{i=1}^m g_i(u)^2\Big)^{1/2},
  \ \max_{1\le i\le m+2}|\langle a_i,h\rangle+b g_i(u)|
                  \right\}.
\]
It is equivalent to the product norm, satisfies \eqref{eq:testnorm}
and induces on $B\times Q$ the distance of $p_s^0$ on $K_\tau$.
For $h=0$ the norm is at most $\sqrt{1+m\tau^2}\,\|u\|_E$,
so \eqref{eq:slice} holds. Choose $D\ge3$ so large that
\[
  D-b>\sqrt{(1-s)^2D^2+1+m\tau^2},\qquad (1-c)D>2b .
\]
Such a choice is possible since $1-s<1$ and $c<1$. For
$r=|x-y|$ and $h=\pm Dr a_i$, the $i$th absolute value at
$(h,\delta_x-\delta_y)$ is at least $(D-b)r$. The first inequality
makes it dominate the square root term and the second makes it
dominate all the other absolute values. This proves \eqref{eq:exposure}.
By Lemma~\ref{lem:translation}, $\F(K_\tau,p_s^0)$ fails the
$(1+\eta_s)$-BAP, where $\eta_s=s\tau/(1024D)>0$.

For an integer $k\ge1$ put
\[
  p_{s,k}(z)=\left(q_s(z)^{2k}+
                   \sum_{i=1}^{m+2}L_{i,s}(z)^{2k}\right)^{1/(2k)} .
\]
This is a norm by Minkowski's inequality. It is smooth off the
origin. Since $q_s^{2k}$ is strictly convex, its sum with the other
convex terms is strictly convex, so the unit ball of $p_{s,k}$ is
strictly convex. Compactness in finite dimension gives uniform
convexity. Moreover
\[
           p_s^0\le p_{s,k}\le (m+3)^{1/(2k)}p_s^0.
\]
Choose $k=k(s)$ with $(m+3)^{1/(2k)}<1+\eta_s$. The conjugation
argument of Corollary~\ref{cor:largep} shows that
$\F(K_\tau,p_{s,k(s)})$ fails the MAP. Taking $s=s_j\downarrow0$
and using \eqref{eq:almosteuclidean} and $\eta_s\to0$ proves the
theorem with $K=K_\tau$ and $p_j=p_{s_j,k(s_j)}$.
\end{proof}

\begin{corollary}\label{cor:cube}
For every $\varepsilon>0$ there is a distance $\rho$ on $[0,1]^4$
with
\[
       |x-y|\le\rho(x,y)\le(1+\varepsilon)|x-y|
\]
such that $\F([0,1]^4,\rho)$ fails the MAP. The metric space embeds
isometrically into a smooth uniformly convex space of finite dimension
independent of $\varepsilon$.
\end{corollary}
\begin{proof}
Use the parametrization of $K_\tau$ in the preceding proof. Its
Euclidean distance lies between the Euclidean distance on the cube
and $\sqrt{1+m\tau^2}$ times that distance. Pull back the distance
of $p_{s,k(s)}/(1-s)$. The upper factor is at most
\[
     \frac{(1+\eta_s)\sqrt{1+s^2}\sqrt{1+m\tau^2}}{1-s}.
\]
First take $\tau$ small and then $s$ small. Scaling a distance by a
constant preserves the isometry class of the free space, by the
inverse scaling of the evaluations.
\end{proof}

\begin{remark}
For either graph above, in any ambient norm, the parameter projection
onto $Q$ and the section at $w=0$ are Lipschitz. Their composition
on $Q$ is the identity. Thus the dual of the free space contains a
complemented copy of $\Lip_0(Q)$ and fails the AP in every case.
The free spaces themselves all admit Schauder bases, as we show next.
\end{remark}

\section{Schauder bases by rectangular interpolation}\label{sec:bases}

We first treat an infinite compact set $K\subset\R^n$ with the Euclidean
metric. After translation and rescaling we may assume that the base point
is $0$ and that $K\subset[-1,1]^n$. We adapt the grid interpolation
of \cite{HP,Grid}, bisecting in one coordinate at a time. This makes each
new vertex the midpoint of an old edge and gives a uniform bound on the
partial sums within each level.

\subsection{Dyadic interpolation}
For the interpolation step use the distance
$d(x,y)=\sum_{i=1}^n|x_i-y_i|$.
Start at level $0$ with the closed unit cubes in $[-1,1]^n$.
To pass from level $j$ to level $j+1$, bisect every box perpendicular
to coordinate $1+(j\bmod n)$. Write $H_j$ for the diagonal matrix
of side lengths at level $j$ and $h_j$ for the shortest side.
All side lengths lie in $[h_j,2h_j]$, and $h_j\to0$.
At each level retain the boxes meeting $K$, denote the set of their
vertices by $V_j$, and put
\[
 N_j=\bigcup_{i=0}^jV_i,\qquad L=K\cup\bigcup_{j\ge0}V_j .
\]
Each retained box has Euclidean diameter at most $2\sqrt n\,h_j$.
Hence $L$ is compact and $\bigcup_jN_j$ is dense in $L$.

For scalar data $f$ on $N_j$, interpolate on each retained box
$a+H_j[0,1]^n$ by
\[
 I_jf(a+H_jt)=\sum_{\varepsilon\in\{0,1\}^n}
 f(a+H_j\varepsilon)
 \prod_{\varepsilon_i=1}t_i\prod_{\varepsilon_i=0}(1-t_i).
\]
The polynomials agree on common faces. On old nodes outside the retained
boxes keep the prescribed values. This defines $I_jf$ on $L$, since
each later vertex belongs to a retained level-$j$ ancestor.
The map $I_j$ is linear and $\Lip(I_jf)\le\Lip(f)$.
Indeed, extend the scalar data without increasing their Lipschitz constant
to the whole level-$j$ grid. Interpolation on all boxes gives the same
values on $L$. Each coordinate slope is a convex combination of parallel
edge slopes, so integration along coordinate segments gives the estimate
for $d$.

The map $f\mapsto I_j(f|_{N_j})$ on $\Lip_0(L,d)$ has a preadjoint
$P_j$, since each output evaluation is a finite linear combination of
node evaluations. Thus $P_j$ is a contractive projection of $\F(L,d)$ onto
$\F(N_j,d)$. For $i\le j$, interpolation at level $j$ preserves the
level-$i$ data and reproduces the multiaffine polynomial of each retained
level-$i$ box on its retained descendants. Thus
\[
 P_iP_j=P_jP_i=P_i,\qquad P_j\mu\longrightarrow\mu
 \quad(\mu\in\F(L,d)).
\]
Convergence holds first on the dense union of the ranges and then by
contractivity on the whole space.

Since every initial cube contains $0$, we have $N_0=\{-1,0,1\}^n$.
To include this first grid in the construction, for $0\le k<n$ put
\[
 N_{k-n}=\{-1,0,1\}^k\times\{0\}^{n-k},\qquad
 P_{k-n}=\widehat R_kP_0,\qquad h_{k-n}=1 ,
\]
where $R_k$ sets the last $n-k$ coordinates of a point of $N_0$
equal to zero. These retractions are contractive and nested, so the
projection identities hold for all $j\ge i\ge-n$, with $P_{-n}=0$.

For $j\ge-n$ let $B=N_{j+1}\setminus N_j$ and $h=h_{j+1}$.
Distinct points of $N_{j+1}$ are at distance at least $h$, and
\[
             u_v=(I-P_j)\delta_v,\qquad \|u_v\|\le h
             \quad(v\in B).
\]
For $j<0$ the retraction moves each new point by one unit.
For $j\ge0$, a new vertex is the midpoint of an edge of a retained
parent box. Both endpoints lie in $N_j$ at distance $h$ from $v$,
and $P_j\delta_v$ is the average of their evaluations.
As the nonzero evaluations on $N_{j+1}$ form a basis of its free space,
the vectors $u_v$ form a basis of $\ran(P_{j+1}-P_j)$.

List the blocks in order of increasing $j$, with any order inside each
block. For $A\subseteq B$, the projection retaining all previous blocks
and the vectors indexed by $A$ in the current block is $Q_A P_{j+1}$,
where $Q_A$ on $\F(N_{j+1},d)$ is given by
\[
 Q_A\delta_v=
 \begin{cases}
 \delta_v,& v\in A,\\
 P_j\delta_v,& v\in N_{j+1}\setminus A .
 \end{cases}
\]
Indeed $Q_A$ fixes $\F(N_j,d)$ and retains exactly the specified
$u_v$, while $P_{j+1}$ annihilates all later blocks.
On each of the two sets the displayed map of points is
$1$-Lipschitz. For $v\in A$ and $w\in N_{j+1}\setminus A$,
\[
 \|\delta_v-P_j\delta_w\|\le d(v,w)+h\le 2d(v,w).
\]
Thus every partial sum has norm at most two. The projection identities
give biorthogonal coordinate functionals by taking differences of
successive partial sums. Since the partial sums eventually fix every
vector in the dense union of the ranges, this gives a Schauder basis
of $\F(L,d)$ with constant at most two.

\subsection{Removing the added vertices}
We now return to Euclidean distance. Since
$|v-w|\le d(v,w)\le\sqrt n\,|v-w|$, the induced isomorphism transfers
the basis to $\F(L)$ with constant at most $2\sqrt n$.
Here and below, transfer by an isomorphism $S$ multiplies the basis
constant by at most $\|S\|\|S^{-1}\|$, by conjugation of the partial sums.

The following estimate is related to the Whitney-net decomposition of
\cite[Lemma~3.3]{FG}. Put $D=L\setminus K$ and $r_v=\dist(v,K)$.
For distinct $v,w\in L$,
\[
                         r_v+r_w\le(4\sqrt n+1)|v-w|.
\]
If one point lies in $K$, this follows from the definition of distance.
Otherwise let $j\ge0$ be the least level for which both points belong
to $N_j$, with $w\in V_j$ after interchanging them if necessary.
They lie on the same grid, so $|v-w|\ge h_j$, while
$r_w\le2\sqrt n\,h_j$ and $r_v\le |v-w|+r_w$.
Choose a nearest point $\pi v\in K$ for each $v\in L$ and put
$b(v)=r_ve_v$ on $D$ and $b(v)=0$ on $K$. The map
\[
 v\longmapsto(\delta_{\pi v},b(v))
       \quad\text{into}\quad\F(K)\oplus_1\ell_1(D)
\]
has Lipschitz constant at most $8\sqrt n+3$, since the distance between
two images is at most $|v-w|+2(r_v+r_w)$. Its linearization is an
isomorphism. The inverse is the inclusion on the first summand and sends
$e_v$ to $(\delta_v-\delta_{\pi v})/r_v$. These molecules have norm
one, so the inverse has norm at most one, and the compositions fix the
generators.

We give a quantitative version of the complemented $\ell_1$ argument
of \cite{CDW}. Let $(Y,\rho)$ be an infinite metric space that is
either compact or unbounded, with
base point $o$. In the compact case choose an accumulation point
$z_*\in Y$ and points $z_j$ with $s_j=\rho(z_j,z_*)>0$ decreasing
by factors of at least four. In the unbounded case take any $z_*\in Y$
and choose the $s_j$ increasing by factors of at least four. Then
$\rho(z_i,z_j)\ge |s_i-s_j|\ge(s_i+s_j)/2$ for $i\ne j$. Define
\[
    g(y)=\big((s_j-2\rho(y,z_j))_+\big)_j,\qquad
    V e_j=(\delta_{z_j}-\delta_{z_*})/s_j .
\]
At most one coordinate of $g(y)$ is positive. Each coordinate is
$2$-Lipschitz, and if $g_i(y),g_j(y')>0$ with $i\ne j$, then
\[
 g_i(y)+g_j(y')\le
 2\big(\rho(z_i,z_j)-\rho(y,z_i)-\rho(y',z_j)\big)\le2\rho(y,y').
\]
Hence the linearization $B$ of $g-g(o)$ has norm at most two.
Also $\|V\|\le1$ and $BV=I$, since $g(z_j)=s_je_j$ and $g(z_*)=0$.
It follows that
\[
 x\longmapsto(x-VBx,Bx)\quad\text{from }\F(Y)
           \text{ onto }\ker B\oplus_1\ell_1
\]
has norm at most five, with contractive inverse $(u,t)\mapsto u+Vt$.
Reindexing the coordinates of $\ell_1\oplus_1\ell_1(D)$ for any
at most countable $D$ therefore gives
\[
             \F(Y)\oplus_1\ell_1(D)\simeq\F(Y)
             \quad\text{with distortion at most }25.
\]
Applying this with $Y=K$ gives a basis of $\F(K)$ with constant
at most $50\sqrt n(8\sqrt n+3)\le550n$.

\subsection{Unbounded sets and other norms}
Passing to the closure preserves the free space isometrically, so the
compact case covers all bounded infinite Euclidean sets. For a closed
unbounded $M\subset\R^n$ with base point $m$, put $N=M\times\{0\}$,
$p=(m,0)$, $a=(m,1)$, and $X=N\cup\{a\}$, based at $a$.
For $x\in N$ define $r_x=|x-a|$, $Jx=(x-a)/r_x^2$.
Then $K'=\{0\}\cup J(N)$ is compact in $\R^{n+1}$. It is bounded
since $r_x\ge1$, and inversion carries each nonzero limit back into
the closed set $N$. The map
\[
           T\delta_x=r_x^2\delta_{Jx}\quad(x\in N)
\]
identifies $\F(X,a)$ with $\F(K',0)$ with distortion at most nine.
Indeed, $|Jx-Jy|=|x-y|/(r_xr_y)$, and for $r=r_x\le r_y=s$,
\[
 \|r^2\delta_{Jx}-s^2\delta_{Jy}\|
 \le (r/s)|x-y|+(1+r/s)(s-r)\le3|x-y|.
\]
At the base point use $\|r_x^2\delta_{Jx}\|=r_x$.
The inverse sends $\delta_y$ to
$|y|^2\delta_{a+y/|y|^2}$ for $y\ne0$ and has the same estimate.

The map $\delta_x\mapsto(\delta_x^{\,p},1)$ for $x\in N$ identifies
$\F(X,a)$ with $\F(N,p)\oplus_1\R$, where $\delta_x^{\,p}$ denotes
evaluation with base point $p$. It preserves distances between evaluations
from $N$, and $|x-p|+1\le\sqrt2\,|x-a|$, so its norm is at most
$\sqrt2$. Its inverse is contractive, sending
$(\delta_x^{\,p},0)$ to $\delta_x-\delta_p$ and $(0,1)$ to
$\delta_p$. By the preceding absorption argument the sum is isomorphic
to $\F(M,m)$ with distortion at most $25$. Transferring the compact
basis from $K'$ gives a bound $Cn$ for an absolute $C$, since
$n+1\le2n$.

Finally, by the symmetric form of John's ellipsoid theorem, every real
$n$-dimensional normed space admits a linear isomorphism onto Euclidean
space of distortion at most $\sqrt n$. Its restriction to $M$ induces
an isomorphism of free spaces with at most the same distortion. This gives
the bound $Cn^{3/2}$ for infinite $M$. For finite $M$ the evaluations
at the nonbase points give the desired finite basis, including the empty
basis of the zero space. This proves Theorem~\ref{thm:bases}.

\section{A planar obstruction to monotonicity}\label{sec:monotone}

We begin with two concentric regular polygons. The graph used to index
their edges is combinatorial. All distances on the vertex set are Euclidean.

\begin{proposition}\label{prop:prism}
Let $N=128$, $R=(2\sin(\pi/N))^{-1}$ and
$v_j=(\cos(2\pi j/N),\sin(2\pi j/N))$. Put
\[
 A=\{Rv_j,(R+1)v_j:0\le j<N\},\qquad E=\F(A).
\]
No hyperplane of $E$ is the range of a contractive projection.
\end{proposition}

\begin{proof}
Join consecutive points on each polygon and join points with the same angular
coordinate on opposite polygons. This gives the prism graph
$C_N\square K_2$. Its edges have length $1$ or $1+\theta$, where
$\theta=2\sin(\pi/N)<1/20$. The minimum distance in $A$ is $1$.
Represent elements of $E$ by real charges $u=(u_a)_{a\in A}$ of total
mass zero and denote the unit point mass at $a$ by $e_a$. Thus
\[
 \|u\|=\sup_{\Lip(g)\le1}\sum_{a\in A}g(a)u_a,\qquad
 \|e_a-e_b\|=|a-b|.
\]
Adding a constant to $g$ leaves the pairing unchanged. For brevity
we write $g(u)$ for this pairing.

Suppose that $P$ is a contractive hyperplane projection. Write
$P=I-f\otimes u$, where $(f\otimes u)y=f(y)u$ and $f(u)=1$.
The function $f$ on $A$ is, up to a constant, a positive linear combination
of indicators of its proper upper level sets. Thus there is such a set
$S$ with $u(S)>0$. Whenever $a\in S$, $b\notin S$ and $g$ is
$1$-Lipschitz with $g(a)-g(b)=|a-b|$, we have
\[
 |a-b|\ge g(P(e_a-e_b))
       =|a-b|-(f(a)-f(b))g(u).
\]
Since $f(a)>f(b)$, it follows that $g(u)\ge0$. Replacing $f,u$ by
$-f,-u$ allows us to take the smaller side of the cut as $S$.

Write $p_a=u_a^+/t$ and $q_a=u_a^-/t$, where
$t=\sum_a u_a^+=\sum_a u_a^->0$. For every graph edge from $a\in S$
to $b\notin S$ we claim
\begin{equation}\label{eq:prism-cut}
                    p_a+q_b\ge1-\theta .
\end{equation}
Indeed, amongst functions $h:A\to\{0,1\}$ with $h(a)=1$ and $h(b)=0$,
the minimum of $h(u)$ is $t(p_a+q_b-1)$. All these functions are
$1$-Lipschitz. For a minimizer take
$g(z)=\max\{h(z),|a-b|-|a-z|\}$. Then $g(a)-g(b)=|a-b|$,
$g$ is $1$-Lipschitz and $0\le g-h\le\theta$. Consequently
$0\le g(u)\le t(p_a+q_b-1+\theta)$.

Three vertex-disjoint crossing edges would give $3(1-\theta)\le2$ by
\eqref{eq:prism-cut}. Suppose both sides have size at least three. If the crossing graph
had no matching of size three, then by K\H{o}nig's matching theorem the crossing edges would
have a vertex cover of size at most two. Removing the cover would disconnect
the prism. Removing any two vertices on the same polygon leaves the other
polygon intact, with a rung from every remaining vertex to it. Removing
one vertex from each polygon leaves two paths joined by a rung.

Suppose $S=\{a,c\}$. If $a,c$ are nonadjacent, one of them has
$p$-mass at most $1/2$. Its three distinct neighbours outside $S$ each
have $q$-mass at least $1/2-\theta$, which is impossible. If $a,c$ are
adjacent, their four outside neighbours are distinct since the graph has
no triangles. Summing \eqref{eq:prism-cut} over the four crossing edges
gives $4(1-\theta)\le2(p_a+p_c)+1\le3$.

It remains to consider $S=\{x\}$, so $u_x>0$. Write $y_-,y_+$ for the two
neighbours of $x$ on its polygon and $y_0$ for its radial neighbour. For
$i\in\{-,+,0\}$ choose $g_i:A\to\R$ subject to
\[
  g_i(y_i)=0,\qquad g_i(x)=|x-y_i|,\qquad
  1\le g_i(z)\le\min\{2,|z-y_i|\}\quad(z\notin\{x,y_i\}).
\]
Every such choice is $1$-Lipschitz, since all values away from $y_i$ lie
in $[1,2]$. We choose them so that
$G=(2g_-+2g_++g_0)/5$ takes the value $21/20$ on $A\setminus\{x\}$.
The minimum attainable at each such point is at most $1$. The distance
between adjacent angular positions on opposite polygons is
$\sqrt{2+\theta}$. Two vertices two steps apart on the same polygon are
at distance at least $2\cos(\pi/N)>1.98$. In particular all nonedges
have length at least $\sqrt2$. At $y_-$ and $y_+$ the maximum of $G$
is at least $(2/5)1.98+(1/5)\sqrt2>21/20$. At $y_0$ it is at least
$(4/5)\sqrt2>21/20$. At every remaining point $z\ne x$ at least one of
$y_-,y_+$ is nonadjacent to $z$, since $x$ is their only common neighbour.
The maximum is at least $1+(2/5)(\sqrt2-1)>21/20$. The available values
at each point form an interval and the choices at distinct points are
independent. This constructs $G$. Now $G(x)\le1+\theta<21/20$, so
$G(u)=(G(x)-21/20)u_x<0$, although $g_i(u)\ge0$ for each $i$.
\end{proof}

\begin{lemma}\label{lem:prism-gap}
There is a number $\kappa>1$ such that every Schauder basis of
$X=E\oplus_1\ell_1$ has basis constant at least $\kappa$.
\end{lemma}

\begin{proof}
We need two features of the finite-dimensional norm on $E$.
By polarity, its unit ball is the convex hull of the molecules
$(e_a-e_b)/|a-b|$, $a\ne b$. Every oriented prism edge $ab$ gives an
exposed vertex. Indeed, the function with values $|a-b|/2$ and
$-|a-b|/2$ at $a,b$, and zero elsewhere, attains $1$ only on that
oriented molecule, since $|a-b|<2$ and distinct points are at distance
at least $1$. If a linear map sends each vertex of the ball to a positive
multiple of itself, it is a positive scalar multiple of the identity.
To see this, sum the four oriented edge differences around any four-cycle
bounding a face of the prism. Their sum is zero, and comparison of the four
coefficients shows that this is their only relation up to scalar
multiples. All four eigenvalues are therefore equal. Consecutive faces
share a rung and all edge differences together span $E$.

The second feature is failure of Hlawka's inequality
\begin{equation}\label{eq:prism-hlawka}
 \|y+z\|+\|z+w\|+\|w+y\|
 \le\|y\|+\|z\|+\|w\|+\|y+z+w\|.
\end{equation}
It holds in $\ell_1$ by summing the scalar inequalities. For scalars of
one sign there is equality. For $0\le a\le b$ and a third scalar $-t$,
$t\ge0$, the right side minus the left is
$2\max\{0,\min\{t,a,a+b-t\}\}$.
Choose vertices $a,b,c,d$ of the inner polygon that form a square of
side length $s$, in cyclic order. Take
$y=e_a-e_b$, $z=e_d-e_a$ and $w=e_c-e_d$. The right side is $4s$,
and the left side is $(2\sqrt2+2)s$. Indeed, $y+z=e_d-e_b$ and $z+w=e_c-e_a$ are differences
along diagonals. The upper bound $\|y+w\|\le2s$ follows by the
triangle inequality. For the matching lower bound use the function
with values $s,0,s,0$ on the square. This function
extends to $A$ with Lipschitz constant one.

Suppose now there are bases with partial sum projections
$P^{(m)}_j$ satisfying $\sup_j\|P^{(m)}_j\|\le1+1/m$. For any selection
$P_m=P^{(m)}_{j_m}$, set $T_m=\pi_EP_m|_E$ and $C_m=\pi_{\ell_1}P_m|_E$.
We claim that $I_E$ is isolated among the possible norm limits of
$(T_m)$. The argument applies equally to subsequences $m\to\infty$.
Choose, on each facet $H$ of $B_E$, a point $r_H$ in its relative
interior, and a supporting functional $f_H$ equal to $1$ on $H$.
There is $\gamma\in(0,1/2)$ such that $\|T-I_E\|\le\gamma$ implies
that $Tr_H$ belongs to the interior of the cone over $H$ for every $H$.
There are only finitely many facets.

Suppose $T_m\to T$ and $\|T-I_E\|\le\gamma$. The inverses of $T_m$ exist
eventually and are uniformly bounded. Given $x\in E$, write
$P_m(T_m^{-1}x,0)=(x,y_m)$, so $\|y_m\|_1\le C\|x\|$ uniformly. By
idempotence and the sum norm,
\[
 \|x\|+\|y_m\|_1
 \le\|P_m(x,0)\|+(1+1/m)\|y_m\|_1,\qquad
 \|P_m(x,0)\|\le(1+1/m)\|x\|.
\]
Since $\|P_m(x,0)\|=\|T_mx\|+\|C_mx\|_1$, we obtain
\[
         \|C_mx\|_1\longrightarrow h(x)=\|x\|-\|Tx\|.
\]
Thus $h$ is a seminorm satisfying \eqref{eq:prism-hlawka}. On the cone
over $H$, the sum of the two convex functions $\|T\,\cdot\,\|$ and $h$
is the linear function $f_H$. Each summand is affine there. The first
agrees with $f_H T$ on a neighbourhood of $r_H$ and hence on the
whole cone. For every vertex $v$ of $B_E$, the point $Tv/\|Tv\|$
therefore lies in all facets containing $v$. Their intersection is
$\{v\}$. The prism-edge argument gives $T=tI_E$, $0<t\le1$. If
$t<1$, then $h=(1-t)\|\cdot\|$ would violate
\eqref{eq:prism-hlawka}. Thus $T=I_E$, proving the claim.

For each $m$, the compressions $\pi_EP^{(m)}_j|_E$ tend in norm to
$I_E$ as $j\to\infty$, since $E$ is finite-dimensional. Choose the first
$j$ at which their distance to $I_E$ is less than $\gamma$, counting
$P_0^{(m)}=0$. Along a common subsequence the chosen compressions and
their predecessors converge. The first limit is $I_E$ by the claim.
The predecessor limit $S$ satisfies $\|S\|\le1$ and
$\|I_E-S\|\ge\gamma$. Successive compressions differ by rank at most
one, so $I_E-S$ has rank one. The Ces\`aro means of the powers of $S$
have norm at most one and converge in finite dimension to the projection
onto $\ker(I_E-S)$. In the complex Jordan form of a power-bounded
matrix, the eigenvalues on the unit circle are semisimple, and averaging
removes all eigenvalues other than $1$. This gives a contractive
hyperplane projection on $E$, contrary to Proposition~\ref{prop:prism}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mono}]
Take an outer vertex $a$ of $A$ as base point, with outward radial
unit vector $v$. Choose $0<r<\kappa-1$, set $t_j=r(1-2^{-j})$ for
$j\ge0$ and put
\[
 x_j=a+t_jv,\qquad x_\infty=a+rv,\qquad
 D=\{x_j:j\ge0\}\cup\{x_\infty\},\qquad M=A\cup D .
\]
The sets meet at $x_0=a$, and $x_\infty$ is the unique accumulation
point of the compact set $M$. First give $M$ the metric $d_\vee$ that
agrees with Euclidean distance on each piece and has
$d_\vee(b,z)=|b-a|+|z-a|$ for $b\in A,z\in D$. A base-point preserving
scalar function then has Lipschitz constant equal to the larger of its
two restriction constants. This identifies the free space isometrically with the sum
\[
        \F(M,d_\vee)=\F(A)\oplus_1\F(D)
                    \cong E\oplus_1\ell_1 .
\]
Indeed the consecutive molecules
$(\delta_{x_j}-\delta_{x_{j-1}})/(t_j-t_{j-1})$, $j\ge1$, form the
unit vector basis of a copy of $\ell_1$ spanning $\F(D)$. Test a finite
linear combination with the piecewise affine function of $t$ whose
slopes are the coefficient signs. The finite span contains each
$\delta_{x_j}$ and its closure contains $\delta_{x_\infty}$.

For every $b\in A$ one has $\langle a-b,v\rangle\ge0$. Thus
$t\mapsto|a+tv-b|$ is nondecreasing for $t\ge0$. Since $|b-a|\ge1$
when $b\ne a$, the two metrics satisfy
\[
          |z-w|\le d_\vee(z,w)\le(1+r)|z-w|\qquad(z,w\in M).
\]
The induced isomorphism of free spaces has distortion at most
$1+r<\kappa$. Every basis of $\F(M)$ for the Euclidean metric with
constant $B$ induces a basis of $E\oplus_1\ell_1$ with constant at
most $(1+r)B$. By Lemma~\ref{lem:prism-gap} this gives
$B\ge\kappa/(1+r)>1$, uniformly over all bases of $\F(M)$.

Finally, start with any basis of $\F(A)$ and append the vectors
$\delta_{x_j}-\delta_{x_{j-1}}$ in increasing order of $j$. They form
a basis by the preceding isomorphism. After $j\ge0$ vectors have been
appended, its partial sum projection is induced by the retraction
fixing $A$ and sending $a+tv$ in $D$ to $a+\min\{t,t_j\}v$. The
monotonicity of $|a+tv-b|$ shows that this retraction is $1$-Lipschitz.
The projection has norm one. Since $\dim\F(A)=2N-1=255$, this holds
at every claimed index.
\end{proof}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author obtained the manuscript
only after an initial request to solve the problem and a series of
follow-up prompts. The author's role was limited to providing these
prompts. The author contributed no original mathematical work or text.

\end{document}